\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem,needspace}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi
\hypersetup{
  pdftitle={Well-founded materialization and the existence property in structural set theory},
  pdfauthor={Zhenyu Sun}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}

\newcommand{\Set}{\mathsf{Set}}
\newcommand{\SIR}{\mathsf{SIZF}_{\mathrm R}}
\newcommand{\SI}{\mathsf{SIZF}}
\newcommand{\IR}{\mathsf{IZF}_{\mathrm R}}
\newcommand{\IZF}{\mathsf{IZF}}
\newcommand{\ZF}{\mathsf{ZF}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\RC}{\mathsf{RC}}
\newcommand{\WFM}{\mathsf{WFM}}
\newcommand{\EW}{\mathsf{EWF}}
\newcommand{\Term}{\operatorname{Term}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Pow}{\mathcal P}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathcal E}
\newcommand{\V}{\mathbb V}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Sh}{\operatorname{Sh}}
\newcommand{\Th}{\operatorname{Th}}
\newcommand{\one}{\mathbf 1}
\newcommand{\zero}{\mathbf 0}
\newcommand{\low}{\Vdash_{\!r}}
\newcommand{\up}{\Vdash_{\!t}}
\newcommand{\exu}{\exists^{\mathrm{ui}}}
\newcommand{\mono}{\lhook\joinrel\longrightarrow}
\newcommand{\iso}{\cong}
\newcommand{\B}{\mathsf B}
\newcommand{\C}{\mathsf C}
\newcommand{\D}{\mathsf D}
\newcommand{\Sc}{S^{\mathrm c}}
\newcommand{\doi}[1]{\textsc{doi}\nobreakspace\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}

\title{Well-founded materialization and the existence property in structural set theory}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\vspace{-\baselineskip}

\begin{abstract}
In $\ZFC$ with a transitive set model of $\ZFC$, we prove Saving's
conjecture on structural intuitionistic set theory with replacement
of contexts and well-founded materialization. This theory has the
disjunction and numerical existence properties but lacks the
existence property. A finite diagram determined up to unique
isomorphism has a distinguished object for which no such diagram
specifies a materialization. In our two-node models, an object with
countable upper component embeds in an extensional well-founded graph
with countable upper component precisely when it has fewer than
$\beth_{\omega_1}$ root points, computed in the root universe. We deduce that material intuitionistic set theory with
replacement cannot prove a particular instance of structural
replacement over a subterminal base.

Independently, replacement on a dense subobject followed by
sheafification shows that even without materialization the structural
theory has exactly the $\Pi^0_2$ consequences of classical
Zermelo--Fraenkel set theory.
\end{abstract}

{\small\tableofcontents}
\clearpage

\section{Introduction}

A natural numbers object has a distinguished zero and successor. Even
if we ask only for its underlying object, we can specify a witness by
giving these two maps as well. The underlying object admits many
automorphisms, whereas between two natural numbers objects there is
exactly one isomorphism preserving zero and successor. Saving's
existence property allows this way of specifying a witness, with an
arbitrary finite diagram in place of the two maps
\cite[Definition~3.5.1]{Saving}.

More generally, suppose that a diagram specifies a set $X$ in this way. The axiom of well-founded
materialization supplies a monomorphism
\[
                        i:X\mono B
\]
and an extensional well-founded relation $R$ on $B$. Such a graph has
no nonidentity automorphisms. Indeed,
if an automorphism fixes all predecessors of a vertex, extensionality
forces it to fix the vertex as well. Induction finishes the argument.
Rigidity concerns a graph once it has been chosen. We shall exhibit an $X$ for which the diagram is determined up to
unique isomorphism but no ambient graph can be specified in this
way.

Write
\[
                S=\SIR,\qquad T=S+\WFM .
\]
Here $S$ is the theory of a constructively well-pointed elementary
topos with a natural numbers object (NNO), full separation and
replacement of contexts. The additional axiom $\WFM$ is the embedding
assertion above, for every $X$ \cite[Lemma~9.1]{Shulman}.
Saving proved the disjunction and existence properties for $S$ and
conjectured that adding $\WFM$ would separate them
\cite[Theorem~3.9.1 and \S 7]{Saving}.

\begin{theorem}\label{main}
The theory $T$ has the disjunction and numerical existence
properties, but fails the structural existence property.
\end{theorem}

Thus a proof of a closed disjunction gives a proof of one disjunct,
and a proof of numerical existence gives a proof for a particular
numeral when the only parameters are those of the NNO diagram. Friedman's general result
\cite{NEP} relates these properties for recursively enumerable
extensions of intuitionistic arithmetic. Here a single construction
gives both conclusions directly.

For the negative assertion we exhibit a closed theorem about graphs.
The proof uses replacement over a subobject of the terminal object.
In material intuitionistic set theory with replacement this
instance is equivalent to a bound on the vertices of a single
diagram. We show that the bound is unprovable.

There is a second distinction between structural and material
replacement. Write $\IR$ and $\IZF$ for material intuitionistic
Zermelo--Fraenkel set theory with replacement and with collection,
respectively. Friedman and \v{S}\v{c}edrov separated these theories
already at the level of provably recursive functions
\cite[\S 3]{FS}. Saving asked where $\SIR$ lies between them in
first-order arithmetic \cite[\S 7]{Saving}. For $\Pi^0_2$ sentences
the answer is at the upper end. We include the structural theory
$\SI$ with collection in the comparison.

\begin{theorem}\label{arith}
Let $\Pi^0_2$ denote prenex sentences $\forall\vec n\,\exists\vec m\,
P(\vec n,\vec m)$ with $P$ bounded. With arithmetic interpreted on the
NNO in structural theories and on the finite von Neumann ordinals
in material theories,
\[
  \Th_{\Pi^0_2}(S)=\Th_{\Pi^0_2}(T)=\Th_{\Pi^0_2}(\SI)
     =\Th_{\Pi^0_2}(\IZF)=\Th_{\Pi^0_2}(\ZF).
\]
\end{theorem}

The theory $\SI$ uses structural collection in place of replacement
of contexts. Given solutions over every point of $U$, collection asks
for a family of solutions after passage to a regular epimorphism
$V\twoheadrightarrow U$. It requires no uniqueness
\cite[\S 7]{Shulman}. The comparison in Theorem~\ref{arith}
concerns only the $\Pi^0_2$ fragment of first-order arithmetic.

In both arguments we apply replacement over a subobject. In
Theorem~\ref{main} the subobject has at most one point, and the
total object of the resulting family supplies a uniform bound.
In Theorem~\ref{arith} the subobject is dense in a sheaf. Sheafifying
the total object then extends the family to the whole base.

\subsection{Contexts and witnesses}\label{language}

We follow the syntax of
\cite[\S\S 3.1--3.5]{Saving}. A context lists object variables
and arrow variables with specified sources and targets. Arrow terms
are formed by identities and composition. Equality is asserted only
between parallel arrows. We write $x\in X$ for a point
$x:\one\to X$, where $\one$ is terminal. Membership in a subobject
means factorization. All notation for objects defined by universal
properties abbreviates quantification over the relevant diagrams.

An isomorphism of two assignments to a context $\Delta$ consists of
isomorphisms on the objects making all the squares for arrow variables
commute. On fixed parameters the components are identities. Formulas
are invariant under these isomorphisms
\cite[Theorem~3.4.4]{Saving}. Write $\exu\Delta\,Q(\Delta)$ if a
solution exists and any two solutions are uniquely isomorphic.

For a theory $\mathcal{U}$, the structural existence property requires that
whenever $\mathcal{U}\vdash\exists\Theta\,F(\Theta)$ there be a context
$\Lambda$, a formula $Q$ and an assignment $c$ of $\Theta$ by terms
in $\Lambda$ such that
\begin{equation}\label{ep}
 \mathcal{U}\vdash\exu\Lambda\, Q(\Lambda),
 \qquad
 \mathcal{U}\vdash\exists\Lambda\,
           \bigl(Q(\Lambda)\land F(c(\Lambda))\bigr).
\end{equation}
Since commutative squares compose, an isomorphism of assignments
to $\Lambda$ induces one on $c(\Lambda)$. Thus the first assertion
of \eqref{ep} fixes the isomorphism type of each selected object
in a given model. This is all we shall use of uniqueness.

Replacement of contexts, denoted by $\RC$, is the scheme
\begin{equation}\label{rc}
 \bigl(\forall u\in U\ \exu\Delta\,F(u,\Delta)\bigr)
 \ \longrightarrow\
 \exists\Delta'\text{ over }U\
          \forall u\in U\ F(u,u^*\Delta').
\end{equation}
Here $U$ is an object, $\Delta'$ is a diagram in the slice over $U$,
and $u^*$ denotes pullback to the point $u$. Fixed parameters give
constant families. The variable point is represented by the diagonal
$U\to U\times U$ over $U$ \cite[\S 7]{Shulman}. Full separation
permits \emph{every} structural formula, including formulas quantifying
over objects, to cut out a subobject of a given object.

A graph $(B,R)$ is presented by a jointly monic pair
$R\rightrightarrows B$. We write $zRx$ when $(z,x)$ belongs to the
relation. A subobject $D$ is progressive if
\[
 \forall x\in B\ \bigl((\forall z\in B\ (zRx\to z\in D))\to x\in D\bigr).
\]
We write $\EW(B,R)$ when the pair is jointly monic, the graph is
well-founded (every progressive subobject is all of $B$), and it
is extensional in the sense that
\[
 \forall x,y\in B\
    \bigl((\forall z\in B\ (zRx\leftrightarrow zRy))\to x=y\bigr).
\]
Separation thus gives induction for arbitrary structural predicates.
A materialization requires no relation on the object being embedded.

\subsection{The two uses of extensionality}

Both parts of Theorem~\ref{main} use a construction with two
levels. Each object $B$ has a set $B^+$ of points at the root
and a map $\rho_B$ from $B^+$ to the points at the upper level.
Different root points can have the same image. For a graph on $B$,
let $P_x$ be the set of root
predecessors of $x$. If the upper graph is extensional,
root extensionality is equivalent to injectivity of
\begin{equation}\label{key}
                         x\longmapsto(\rho_B x,P_x).
\end{equation}
For disjunction we are free to enlarge the upper graph. We arrange
that the $P_x$ distinguish all points in each fiber of $\rho_B$.
In the argument against existence, a proposed definition fixes
the upper graph up to isomorphism. Now \eqref{key} bounds the size of each fiber in terms
of the fibers below it. In Section~\ref{size} we determine the exact
bound and in Section~\ref{negative} we construct a sentence that
requires a set of root points of the first excluded cardinality.

For Theorem~\ref{main} and its consequences about witnesses we
work in classical $\ZFC$ with a transitive set model of $\ZFC$,
as in \cite[\S 2.4]{Saving}. Taking a countable elementary submodel
and its transitive collapse allows us to use ordinary generic
extensions. This assumption is on the metatheory. The interpretation
in Section~\ref{boolean} proving Theorem~\ref{arith} is carried out
formula by formula in $S$, independently of the model constructions.

\section{Gluing and predecessor sets}\label{glue}

In the proof of disjunction the upper judgment is provability.
Replacing it by truth in a classical model would decide a disjunction
without giving a proof of either disjunct. In the argument against
existence we need to hold a classical model fixed while changing
the sets available at the root. We give the common construction first.

\subsection{The two judgments}

Let $W$ be a transitive set model of $\ZFC$. We write $\up B$ for
the upper judgment and use either of the following interpretations.
\begin{enumerate}[label=(\roman*)]
\item \emph{Provability.} Let $H$ be a consistent extension of $T$ by
constants and axioms such that every provable existential sentence
with named parameters has named witnesses. We require the same
for finite tuples. Upper objects are object names and upper arrows
are closed arrow terms modulo provable equality. The judgment
$\up B$ means $H\vdash B$ on representatives. In particular a
universal judgment means a proof of the universal formula.
One cannot infer such a proof merely from proofs of its named
instances. We require codes in $W$ for the language, axioms and
finite proof relation of $H$, with correctness of a proof absolute
between $W$ and the metatheory. Thus the term sets and their
quotients by provable equality belong to $W$. The construction
in Section~\ref{positive} uses arithmetic codes.
\item \emph{Truth.} Put $M=L^W$, the constructible universe of $W$.
The upper category is $\Set(M)$, with sets and functions belonging
to $M$. The judgment $\up B$ means truth in that category.
\end{enumerate}
In either case upper judgments are closed under intuitionistic
deduction, upper existentials have witnesses, and the axioms of $T$
hold above. For the second case this follows from $\ZFC$ in $M$.
For an upper object $A$ write $\Gamma A$ for its set of upper
points in $W$, using a fixed upper terminal object. In case~(i)
we take provable equality classes of point terms. In case~(ii)
we identify $\Gamma A$ with $A$. The functor $\Gamma$ takes any
cone judged to be a finite limit to a limit of sets. Apply its
universal property to points, using witnessing for existence and
the upper equality judgment for uniqueness.

A root object $X$ and an arrow $f:X\to Y$ are given by
\[
 \begin{gathered}
 X=(X^+,X^-,\rho_X:X^+\to\Gamma X^-), \qquad f=(f^+,f^-),\\
                  \rho_Y f^+=\Gamma(f^-)\rho_X .
 \end{gathered}
\]
The positive sets, functions and structure maps belong to $W$.
The superscript $-$ denotes upper data. In $\up B$ with root parameters
we always take their upper components.

Write $\low B$ for the root judgment. An equation holds if it holds
in both components. Conjunction and disjunction have their ordinary
metatheoretic meanings, $\top$ holds and $\bot$ does not. Existence
requires a root witness of the specified sort. Finally,
\begin{align*}
 \low(B\to C)
   &\iff \up(B\to C)\ \text{ and }\quad
          \bigl((\low B)\Longrightarrow(\low C)\bigr),\\
 \low\forall x\,B(x)
   &\iff \up\forall x\,B(x)\ \text{ and }\
           \low B(b)\ \text{for every root assignment }b .
\end{align*}
These are the Friedman slash with provability in the first case
\cite[\S 4]{Saving} and two-node Kripke forcing in the second.
Induction gives persistence,
\begin{equation}\label{persist}
                          \low B\ \Longrightarrow\ \up B .
\end{equation}
The judgments are invariant under isomorphisms of parameters.
For example, an arrow witness is transported by composing with
the object isomorphisms and their inverses.

For soundness at the root, consider deductions in the structural
language from axioms verified there. The extra axioms of $H$ in
case~(i) are used only above. Induct on a deduction with hypotheses
true at the root. In implication and universal introduction, the extra
upper judgment follows by applying the deduction at the upper level
to the undischarged hypotheses, which persist by \eqref{persist}.
The root test follows from the induction hypothesis. Disjunction
and existential elimination use the actual disjunct or witness at
the root. The equations respect composition and substitution.
Thus it suffices to verify the axioms at the root.

For each fixed formula the root judgment is definable in $W$.
In the first case its upper clauses use proof codes, and in the
second they relativize quantifiers to the definable class $L$.
This is why separation and collection in $W$ apply to the
judgments below. There is no appeal to a truth predicate for $W$
inside $W$.

\Needspace{12\baselineskip}
\subsection{The structural axioms}

\begin{lemma}\label{base}
Both root judgments validate $S$.
\end{lemma}
\begin{proof}
We give constructions for the axioms of
\cite[\S\S 3.7--3.8]{Saving}. In the syntactic case each upper
construction is chosen with a proof of its defining property.
That proof supplies the upper clauses, including those universally
quantified over test objects.

\smallskip\noindent
\emph{Limits and subobjects.}
Take finite limits in the two components. Preservation by $\Gamma$
supplies the structure map, and the two mediating arrows commute
with that map by uniqueness in the limit of sets. A root point of
$X$ is determined by $s\in X^+$, its upper point being $\rho_Xs$.
A map is monic at the root exactly when its positive function is
injective and its upper arrow is judged monic. Necessity follows
by testing on points and by persistence, and the converse follows
by cancellation in both components. Likewise an isomorphism amounts
to a positive bijection and an upper isomorphism. The two inverses
necessarily commute with the structure maps.

Identify the points of an upper subobject $D^-\mono X^-$ with
their images. To specify a root subobject over it we can take
any subset
\[
                     D^+\subseteq\rho_X^{-1}(\Gamma D^-).
\]
Indeed, the upper lift of $\rho_Xs$ is unique for $s\in D^+$,
and these lifts define the structure map. Conversely every root
mono has this form up to isomorphism. Root membership of a point
is just positive membership. Inclusion of subobjects requires both
positive inclusion and upper inclusion, since the two factorizations
are compatible by upper monicity.

Given a formula $B(x)$, choose its separating subobject above and put
\[
                      D^+=\{s\in X^+:\low B(s)\}.
\]
Persistence gives the required containment. The equivalence defining
separation holds at both levels. To construct the subobject classifier
use the upper classifier and set
\[
 \Omega^+=\{(b,q)\in\{0,1\}\times\Gamma\Omega^-:
                         b=1\Rightarrow q=\mathsf{true}^-\},
 \qquad \rho_\Omega(b,q)=q .
\]
Truth is $(1,\mathsf{true}^-)$. For a subobject $D$ with upper
characteristic arrow $\chi^-$ the positive characteristic function is
\[
            s\longmapsto
            \bigl(\mathbf{1}_{D^+}(s),\Gamma(\chi^-)(\rho_Xs)\bigr).
\]
The square is a pullback in both components. Conversely a root
pullback is an upper pullback by persistence and a positive pullback
by testing on points. The first test fixes $\chi^-$ and the second
fixes the indicator. Compatibility fixes the remaining coordinate.

\smallskip\noindent
\emph{Exponentials and recursion.}
Over the upper exponential take the set
\[
 (Y^X)^+=\{(u,v): u:X^+\to Y^+,\ v\in\Gamma((Y^-)^{X^-}),
                  \ \rho_Yu=\Gamma(\widetilde v)\rho_X\},
\]
where $\widetilde v:X^-\to Y^-$ corresponds to $v$. The structure
map projects to $v$. Evaluation uses $u$ at the root. For the transpose
of $g:Z\times X\to Y$, a point $s\in Z^+$ gives the function
$g^+(s,-)$ paired with the upper transpose evaluated at $\rho_Zs$.
Each coordinate is forced by the required equations.

Take $\omega^W$ over the upper NNO and send $k$ to the upper
numeral $\bar k$. For any recursion problem, solve it in both
components. Induction on $k$ gives compatibility, also in the
presence of a parameter object. Componentwise uniqueness gives
uniqueness at the root. These constructions give the elementary
topos axioms and a parametrized NNO. The Heyting pretopos axioms
follow intuitionistically from the elementary topos axioms.

\smallskip\noindent
\emph{Constructive well-pointedness.}
A mono through which every point factors is positively bijective
and upper invertible, hence invertible. The initial object has
empty positive component and initial upper component. It has no
point at either level. For subobjects $D,E$ of a root object
take the positive union over the upper union. Compatibility needs only
\[
     \Gamma D^-\cup\Gamma E^-\subseteq\Gamma(D^-\cup E^-)
\]
with subobjects identified with their images. The inclusion
criterion gives the least upper bound. If two subobjects cover $\one$,
one contains the root point and so is all of $\one$.

Finally let $f:X\to Y$ be epic at the root. Form the subobject of
$Y$ with positive part $f^+(X^+)$ and upper part $Y^-$. Its
characteristic arrow agrees with truth after composition with $f$,
and therefore everywhere. Thus $f^+$ is onto. In particular an
epimorphism onto $\one$ has a section.

\smallskip\noindent
\emph{Replacement of contexts.}
Assume the premise of \eqref{rc} at the root. Upper replacement
gives a diagram $\Delta^-$ over $U^-$ with the required property.
For each $s\in U^+$ take a root solution $C_s$. Persistence
and upper uniqueness give an upper isomorphism of diagrams
\[
                   \iota_s:C_s^-\ \xrightarrow{\ \sim\ }\
                         (\Delta^-)_{\rho_U(s)} .
\]
The choices of solutions, fiber diagrams and isomorphisms with
their inverses can all be made in $W$ by collection followed by
choice. In the syntactic case these choices include the relevant
upper proofs.

For each new object variable $A$ use the disjoint union of the
$C_s^+(A)$ over $s\in U^+$. Its structure map on the $s$-summand is
\[
 C_s^+(A)\ \xrightarrow{\rho}\ \Gamma C_s^-(A)
       \ \xrightarrow{\Gamma\iota_s(A)}\
       \Gamma\bigl((\Delta^-)_{\rho_U(s)}(A)\bigr)
       \ \longrightarrow\ \Gamma(\Delta^-(A)),
\]
where the last map comes from the fiber inclusion. Take the given
positive arrows on the summands. The squares for $\iota_s$ give
compatibility, also for arrows to or from fixed parameters, on
which the comparison is the identity under the fiber identifications.
The fiber at $s$ is isomorphic to $C_s$ by the positive identities
and $\iota_s$. It therefore satisfies $F$. The diagram $\Delta^-$
supplies the upper universal clause.
\end{proof}

\subsection{Extensionality in a fiber}

We may now describe a root relation by its upper relation and
a positive relation whose edges map to upper edges. For a graph
on $B$ put
\[
                        P_x=\{z\in B^+:zR^+x\}.
\]

\Needspace{9\baselineskip}
\begin{lemma}\label{ew}
Suppose $\up\EW(B^-,R^-)$. The root graph is extensional if and
only if \eqref{key} is injective. If in addition $R^+$ is well-founded
in $W$, then root extensionality implies $\low\EW(B,R)$.
\end{lemma}
\begin{proof}
The assertion that $x$ and $y$ have the same predecessors at the
root entails equality $P_x=P_y$. Its upper clause entails
$\rho_Bx=\rho_By$ by upper extensionality. Conversely, equality of
the images gives the upper equivalence of the predecessor predicates
for every upper vertex. Equality of the positive predecessor sets
then supplies both root implications for each root vertex. This
proves the criterion for extensionality.

Let $D$ be progressive at the root. Its upper component is full by
persistence and upper well-foundedness. Hence if $P_x\subseteq D^+$,
the upper clause saying that all predecessors of $\rho_Bx$ lie in
$D^-$ is already satisfied. Progressiveness gives $x\in D^+$.
Induction on $R^+$ in $W$ gives $D^+=B^+$, as required.
\end{proof}

For example, two vertices with no positive predecessors may coexist
if their images differ. Over a fixed upper vertex there can be only
one such vertex. This distinction will allow a different copy of the
empty set at each level of the next construction.

\section{Disjunction and numerical witnesses}\label{positive}

Suppose two points of $X$ have the same upper image. To separate
their images in a materialization, we can give each of them a single
predecessor carrying its name. The predecessors must in turn be
distinguished, and we shall use ordinary set membership to do so.
For this to work, the upper graph must accommodate an edge at each
finite depth. It is important that the upper language need never
contain a map enumerating these edges.

\Needspace{9\baselineskip}
\begin{lemma}\label{chain}
For each external $d\in\N$, the theory $T$ proves that every $X$
admits a materialization $i:X\mono B$ with points $c_0,\ldots,c_d$
such that
\[
      c_{k+1}\,R\,c_k\quad(0\le k<d),\qquad
      c_0\,R\,i(x)\quad(x\in X).
\]
\end{lemma}
\begin{proof}
First observe that a well-founded graph admits no cycle of any
fixed positive finite length. Given a cycle with vertices
$a_0,\ldots,a_{m-1}$, the predicate $\bigwedge_{\ell<m}x\ne a_\ell$
is progressive. If $x$ were a listed vertex, one of its predecessors
would be a listed vertex as well. Induction now gives a contradiction
at $a_0$. In particular the relation is irreflexive.

Start with a materialization of $X$ provided by $\WFM$. For any
extensional well-founded graph on $A$, its predecessor map
$p:A\to\Pow A$ is monic. Define a relation on the power object by
\[
                 U\,R'\,V\quad\Longleftrightarrow\quad
                         \exists a\in V\ (U=p(a)).
\]
The predecessors of $V$ are precisely the $p(a)$ for $a\in V$,
so monicity of $p$ gives extensionality. The predecessors of $p(a)$
are the images of the predecessors of $a$. Thus a progressive
subobject contains every $p(a)$ by induction on $A$, and then
every $V$ by progressiveness. The point $A\in\Pow A$ lies outside
$p(A)$, since $A=p(a)$ would imply $aRa$. It has every $p(a)$
as a predecessor.

Repeat this enlargement $d+1$ times, transporting the old points
by $p$ at each step. Call the successive new points
$c_d,c_{d-1},\ldots,c_0$. If $f$ is the current embedding of $X$,
one final enlargement permits the map
\[
                            x\longmapsto\{c_0,f(x)\}.
\]
Equality of two such pairs implies $f(x)=c_0$ or $f(x)=f(y)$.
The first alternative is impossible, so the map is monic. Each
image has $p(c_0)$ as a predecessor. Transporting the $c_k$ once
more gives the required points.
\end{proof}

\paragraph{A conservative extension.}
Name a terminal object using its existence axiom. At each of
countably many stages perform two operations. First add fresh
witnesses, with their defining assertions, for all existential
sentences proved at the preceding stage, allowing all constants
already introduced. This is the ordinary witness construction
used also by Saving \cite{SavingMO}. Second, for every previously
named $X$ add one graph, one embedding $i_X$ and a list of constants
$c_k$ indexed by the external natural numbers, imposing the
assertions of Lemma~\ref{chain} for every $d$ on these same data.

A finite deduction uses a bounded portion of each of finitely
many lists. Lemma~\ref{chain} supplies all the required finite
tuples. Existential elimination removes their fresh names, just
as it removes the ordinary witness names. Each stage is therefore
conservative over the preceding one. Finiteness of deductions also
shows that the union $H$ is conservative over $T$ and has all the
required witnesses. Indexing fresh names by stages and proof codes
makes this construction available in $W$, whose natural numbers
are standard. The consistency of $T$ follows from the transitive
model assumption, so $H$ is consistent.

The new constants can occur as parameters in the old axiom schemes
by instantiation of their universal closures. For any fixed $k<\ell$,
the equality $c_k=c_\ell$ would give a
finite cycle. The same holds for $i_X(x)=c_k$. Thus $H$ proves
the corresponding inequalities separately. What we have adjoined
is a sequence of names in the metatheory. An arrow from the upper
NNO satisfying all the descent equations internally would contradict
well-foundedness.

\Needspace{9\baselineskip}
\begin{prop}\label{disj}
The root judgment with upper theory $H$ validates $\WFM$.
Consequently $T$ has the disjunction and numerical existence properties.
\end{prop}
\begin{proof}
For a root object $X$ use the graph just named for $X^-$. In $W$
choose a transitive set $D$ with $X^+\subseteq D$. Take as positive
vertices
\[
              \{\widehat s:s\in X^+\}\ \amalg\ (D\times\omega).
\]
The structure map and all the positive edges are given by
\[
\begin{array}{lll}
 \rho(\widehat s)=i_{X^-}(\rho_Xs), &&
             (s,0)\,R^+\,\widehat s,\\[2pt]
 \rho(a,k)=c_k, &&
             (b,k+1)\,R^+\,(a,k)\quad\text{for }b\in a .
\end{array}
\]
Here an upper arrow acts on points by $\Gamma$. The chain equations
make the structure map preserve edges. Set induction on $a$
simultaneously for all $k$ puts every $(a,k)$ in any progressive
subset, and then puts every $\widehat s$ in it as well.

The two summands have disjoint upper images by the finite-cycle
argument and consistency. Within the second summand equal upper
images force the same $k$. Equality of predecessor sets then forces
the same $a$, by transitivity of $D$ and extensionality of sets.
In the first summand the single predecessor determines $s$.
Lemma~\ref{ew} applies. The maps $s\mapsto\widehat s$ and $i_{X^-}$
give the required monomorphism.

By Lemma~\ref{base} all axioms of $T$ now hold at the root.
If $T\vdash P\lor Q$ for sentences, the root judgment supplies
one disjunct. Persistence gives an $H$-proof of that disjunct,
and conservativity gives a $T$-proof.

For numerical existence, suppose $T$ proves $\exists n\in N\,P(n)$
with only the NNO diagram as background, universally quantified
over such diagrams. Specialize at the root NNO of Lemma~\ref{base}.
A witness is an actual $k\in\omega^W=\omega$. Its upper image is
$\bar k$, so $H$ proves $P(\bar k)$ on the named upper NNO.
The unique isomorphism of NNO diagrams transports the numeral.
Thus $H$ proves the assertion for every NNO diagram, and this
last assertion is in the original language. Conservativity gives
the universally quantified assertion in $T$.
\end{proof}

\section{The size of a materialization}\label{size}

We now use classical truth above the root. Fix a countable transitive
model $M$ of $\ZFC+V=L$ by passing to the constructible universe of a
countable transitive model of $\ZFC$. Let $W=M[G]$ be any set
forcing extension. The two models have the same ordinals and
$L^W=M$ \cite[Chapters~13--15]{Jech}. A root object is now a map
$\rho_X:X^+\to X^-$ in $W$ with $X^-\in M$. Upper arrows must
belong to $M$.

All sizes in this section are measured in $W$, even for sets in $M$.
In particular the external countability of $M$ gives no countability
assertion in $W$. For an infinite cardinal $\theta$ of $W$ put
\[
               \kappa_\theta=\beth_{\theta^+},\qquad
               \beth_0=\aleph_0 ,
\]
where $\theta^+$ in the subscript is the successor cardinal.
The beth sequence is strictly increasing and continuous, so
$\kappa_\theta$ is a strong limit of cofinality $\theta^+$.
Thus sets of size below $\kappa_\theta$ are closed under the two
operations suggested by \eqref{key}, taking power sets and forming
unions of at most $\theta$ sets.

\Needspace{10\baselineskip}
\begin{theorem}\label{bound}
A root object $X$ admits a materialization $X\mono B$ with
$|B^-|\le\theta$ if and only if
\begin{equation}\label{cutoff}
                       |X^-|\le\theta,\qquad |X^+|<\kappa_\theta .
\end{equation}
\end{theorem}
\begin{proof}
Suppose first that $\low\EW(B,R)$ and $|B^-|\le\theta$.
The upper relation has a rank function in $M$. This function
still witnesses well-foundedness in $W$. For $b\in B^-$ let
$F_b=\rho_B^{-1}(b)$. Compatibility of edges and Lemma~\ref{ew}
give an injection
\begin{equation}\label{inj}
             F_b\ \mono\ \Pow\Bigl(\bigcup_{cR^-b}F_c\Bigr),
                    \qquad x\longmapsto P_x .
\end{equation}
Induction along $R^-$ bounds each $|F_b|$ strictly below
$\kappa_\theta$. Indeed, at most $\theta$ fibers enter the union
at any step, and one more power set still has size below
$\kappa_\theta$. A final union gives $|B^+|<\kappa_\theta$.
Both components of the embedding are injective, so \eqref{cutoff}
follows.

For the converse we want many distinct predecessor sets over
very few upper vertices. The rank map on the cumulative hierarchy
does exactly this. In $W$ we have
\[
                        |V_{\omega+\beta}|=\beth_\beta .
\]
Indeed $V_\omega$ is the countably infinite set of hereditarily
finite sets. The successor step takes a power set. At a nonzero limit
$\delta$ the union has size $\sup_{\beta<\delta}\beth_\beta$,
since this supremum is already at least $|\delta|$.
Choose $\beta<\theta^+$ so that, for $\alpha=\omega+\beta$,
there is an injection $h:X^+\to V_\alpha^W$ in $W$.

Choose in $M$ a bijection $i:X^-\to\mu$ onto an ordinal.
The ordinal $\alpha$ also belongs to $M$, even though the map
$h$ need not. Take the upper graph to be the strict order on
$\alpha+\mu$. Its size in $W$ is at most $\theta$, since
$|\alpha|\le\theta$ and $i$ remains a bijection. Use
$V_\alpha^W\amalg\{\widehat x:x\in X^+\}$ at the root, with
\[
\begin{array}{lll}
 \rho(v)=\operatorname{rank}(v), &&
              u\,R^+\,v\quad\text{for }u\in v,\\[2pt]
 \rho(\widehat x)=\alpha+i(\rho_Xx), &&
              h(x)\,R^+\,\widehat x .
\end{array}
\]
There are no other positive edges. The structure map strictly
increases along edges, giving compatibility and well-foundedness.
The two summands have disjoint upper images. In the first summand
a predecessor set determines the vertex by transitivity and
extensionality, and in the second it does so by injectivity of $h$.
Lemma~\ref{ew} gives the graph. The embedding uses $x\mapsto\widehat x$
below and $y\mapsto\alpha+i(y)$ above.
\end{proof}

\Needspace{9\baselineskip}
\begin{cor}\label{semwfm}
The two-node model validates $T$. Among objects with at most
countable upper component in $W$, the least size of $X^+$ that
precludes a materialization with countable upper graph is
\[
                               \kappa=(\beth_{\omega_1})^W .
\]
\end{cor}
\begin{proof}
For unrestricted materialization take any infinite $\theta$ bounding
both component sizes, and apply Theorem~\ref{bound} and
Lemma~\ref{base}. For the second assertion take $\theta=\aleph_0$.
\end{proof}

The bound concerns the size of the \emph{ambient graph}. For example,
give a set of size $\kappa$ a singleton as upper component. It has a
materialization, but every materialization has uncountably many upper
vertices. We next specify such a set by a formula that works in every
extension $W$.

\section{An existential theorem without a definable witness}\label{negative}

There is a difficulty in using the example at the end of
Section~\ref{size}. We have specified a set in each of our models.
To refute the existence property we need a theorem of $T$. The
following elementary application of replacement separates these
two requirements.

Fix a parameter-free formula $\D(\Delta)$ on a finite diagram with
a distinguished object $A$. Put $\C=\exu\Delta\,\D(\Delta)$.
For a graph context $\Theta=(B,R,d_0,d_1:R\rightrightarrows B)$
write
\begin{equation}\label{counter}
 F(B,R)=\EW(B,R)\ \land\
       \bigl(\C\to\exists\Delta\,
              (\D(\Delta)\land\exists i:A\mono B)\bigr).
\end{equation}
Here and below the notation $\exists i:A\mono B$ includes the
condition that $i$ be monic. The graph is quantified \emph{outside}
the implication.

\Needspace{9\baselineskip}
\begin{prop}\label{conditional}
For every such $\D$ we have $T\vdash\exists\Theta\,F(B,R)$.
\end{prop}
\begin{proof}
Separate $U=\{*\in\one:\C\}$. For $u\in U$ the assertion that
there is a solution of $\D$ unique up to unique isomorphism
is just $\C$, which follows from $u\in U$. Apply \eqref{rc} over
$U$ and denote the total object for $A$ by $A'\to U$.
Materialize $A'$ to obtain a graph $(B,R)$ and a mono $A'\mono B$.

Assume now that $\C$ holds. The resulting point of $U$ gives a
fiber satisfying $\D$. Its carrier embeds in $A'$ by pullback
of the mono $\one\to U$. Composing with $A'\mono B$ proves
\eqref{counter}.
\end{proof}

The object $A'$ used here is itself specified in the sense of
\eqref{ep}. To see this, include in a context $\Xi$ a terminal
object, the subobject $U$ defined by $\C$, and the whole diagram
$\Delta'$ over $U$. Let $L(\Xi)$ assert these conditions, including
$\D(u^*\Delta')$ for all $u\in U$. Then
\begin{equation}\label{total}
                         S\vdash\exu\Xi\,L(\Xi).
\end{equation}
Existence is the replacement step above. For uniqueness, identify
the terminal objects and the two subobjects $U$ by their unique
isomorphisms. Given two diagrams over this base and corresponding
total objects $Y,Z$, a point $y\in Y$ determines a point $u$ of
$U$. The unique isomorphism of the two fiber diagrams at $u$
sends the lift of $y$ in the fiber to a point over $u$, and hence to
a well-defined $z\in Z$. Full separation cuts out
this relation in $Y\times Z$. Its projection to $Y$ is bijective
on points. It is therefore monic by the generator property
and invertible by strong generation. The resulting
maps commute with the arrows and are mutual inverses to the maps
obtained by reversing the diagrams, as one checks on points.
Any isomorphism over $U$ agrees with them on every fiber, hence
everywhere. This proves \eqref{total} without choosing a family
of isomorphisms.

Only the last step of Proposition~\ref{conditional} assumes $\C$.
It will suffice to arrange that $\C$ hold in every two-node model
of Section~\ref{size} and that each solution at the root have
$|A^+|=\kappa$.

\subsection{A well-order visible at the root}

We first recover the category of sets of $W$ by means of a
parameter-free formula. Put
\[
 p=\forall X,Y\ \forall f,g:X\to Y\
       \bigl(f=g\lor\neg(f=g)\bigr),\qquad
 K(X)=(p\to\Term(X)),
\]
where $\Term(X)$ says that $X$ is terminal. We have $\up p$ by
classical logic. At the root the two points of $(2,1,!)$ are
distinct but have the same upper image. Their equality fails at the
root and its negation fails by persistence. Thus $\nVdash_{\!r}p$.
The implication clause gives
\[
                       \low K(X)\quad\iff\quad |X^-|=1 .
\]
Between two such objects every positive function lifts uniquely
to an arrow. Every set of $W$ occurs by taking the map to a singleton.

An ordinary implication about these objects would still impose
a condition above the root. To remove that condition we translate
a structural formula $B$ in primitive syntax as follows. Relativize
object quantifiers to $K$, leave arrow sorts unchanged, and enclose
\emph{every} subformula after translation in $p\lor(-)$.
In particular the rules include
\[
\begin{aligned}
 (f=g)^\circ &= p\lor(f=g),&
 \bot^\circ &=p\lor\bot,\\
 (B\to C)^\circ &=p\lor(B^\circ\to C^\circ),&
 (\exists X\,B)^\circ &=p\lor\exists X\,(K(X)\land B^\circ),\\
 (\forall X\,B)^\circ &=p\lor\forall X\,(K(X)\to B^\circ),&
 (\forall f\,B)^\circ &=p\lor\forall f\,B^\circ .
\end{aligned}
\]
The inserted $p$ and $K$ are left as written. For parameters whose
objects satisfy $K$ at the root, we claim
\begin{equation}\label{decode}
              \low B^\circ(\xi)
                 \quad\iff\quad \Set(W)\models B(\xi^+).
\end{equation}
Every translated subformula holds above, for all upper parameters.
Consequently the upper requirements for implication and universal
quantification are automatic. At the root the disjunct $p$ is
unavailable. Equality of arrows reduces to equality of their
positive functions, since the upper maps between singletons are
unique. The descriptions of objects and arrows satisfying the
restriction give both directions for the quantifiers. This proves
\eqref{decode} by induction.

Take $\Delta=(A,E,e_0,e_1:E\rightrightarrows A)$.
Let $\B(\Delta)$ say that the maps are jointly monic and present
a strict well-order of $A$ with the following properties.
\begin{enumerate}[label=(\roman*)]
\item The order is infinite and no proper initial segment is
equipotent to the whole order.
\item For each proper initial segment $I$, the power set of $I$
injects into some proper initial segment.
\item Every map from the natural numbers into $A$ has a strict
upper bound for its image.
\end{enumerate}
Require also that no proper initial segment, with the induced
order, have all three properties. This last test uses just the
three displayed conditions, so the definition is finite. In the
classical formula a well-order is a strict linear order in which
every inhabited subobject has a least element. The proper initial
segments are the strict predecessor sets of points. Infinitude
can be expressed by an injection from an NNO, and both the NNO
and power objects are specified by universal properties. We expand
these descriptions before applying $(-)^\circ$. In particular the
joint monicity clause is
\[
 \forall Y\ \forall s,t:Y\to E\
   \bigl((e_0s=e_0t\land e_1s=e_1t)\to s=t\bigr).
\]

In $\Set(W)$ the first condition makes the order type an infinite
initial ordinal. The other two say that it is a strong limit and
has uncountable cofinality. The least such ordinal is $\kappa$.
Indeed $\beth_{\omega_1}$ has both properties. Conversely, for
any such $\nu$ we have $\aleph_0<\nu$ and then
$\beth_\alpha<\nu$ for every countable $\alpha$. Use the strong
limit property at successors and uncountable cofinality at countable
limits. Taking the supremum gives $\kappa\le\nu$.

We now specialize Proposition~\ref{conditional} to the fixed formula
\begin{equation}\label{diagram}
             \D(\Delta)=K(A)\land K(E)\land\B^\circ(\Delta).
\end{equation}

\Needspace{9\baselineskip}
\begin{lemma}\label{rigid}
In every two-node model of Section~\ref{size}, $\low\C$.
For every root solution of $\D$, $|A^+|=\kappa$ in $W$.
\end{lemma}
\begin{proof}
Above the root a solution consists of two singletons and the
unique arrows between them. At the root, \eqref{decode} identifies
the positive diagrams with presentations of the well-order of
type $\kappa$. To obtain one, take its usual edge set in $W$ and
give both objects upper singletons. This also proves the size
assertion for every solution.

Between two positive presentations the unique order isomorphism
determines the edge map, since each ordered pair in the relation
has exactly one representative. These isomorphisms lift uniquely
to root arrows. The upper existence and uniqueness clauses hold
for the singleton diagrams. Thus both levels satisfy the assertions
required for $\exu$.
\end{proof}

\subsection{Collapsing the upper carrier}

\Needspace{9\baselineskip}
\begin{prop}\label{noep}
For $\D$ as in \eqref{diagram}, the theorem
$\exists\Theta\,F(B,R)$ of Proposition~\ref{conditional} admits
no witness of the form \eqref{ep} in $T$.
\end{prop}
\begin{proof}
Suppose $\Lambda,Q,c$ supplied such a witness. Interpret the
second assertion of \eqref{ep} in $\Set(M)$, which models $T$.
Choose an assignment $\lambda_0$ there satisfying
$Q(\lambda_0)\land F(c(\lambda_0))$. Let $B_0$ be the carrier
of the selected graph $c(\lambda_0)$.

Only now choose the extension $W$. In $M$ take an infinite
cardinal $\lambda\ge |B_0|^M$ and force with finite partial maps
from $\omega$ to $\lambda$, with stronger conditions extending
weaker ones. The requirements to include any given integer in
the domain and any given ordinal below $\lambda$ in the range
are dense. Thus the generic union maps $\omega$ onto $\lambda$.
In $W=M[G]$ the set $B_0$ is at most countable.

By Corollary~\ref{semwfm} the two-node model for $W$ validates $T$.
The second assertion of \eqref{ep} now provides a root assignment
$\xi$ with
\[
                     \low\bigl(Q(\xi)\land F(c(\xi))\bigr).
\]
By persistence $\xi^-$ satisfies $Q$ in $\Set(M)$. Applying the
first assertion of \eqref{ep} in this same upper category yields
an isomorphism $\xi^-\iso\lambda_0$ in $M$. It restricts to the
data selected by $c$. Hence the carrier $B$ at the root satisfies
\[
              B^-\iso B_0\text{ in }M,\qquad |B^-|\le\aleph_0
                    \text{ in }W .
\]
By Lemma~\ref{rigid} the antecedent $\C$ of \eqref{counter} holds
at the root. Its consequent gives a materialization $A\mono B$
of a solution with $|A^+|=(\beth_{\omega_1})^W$. This contradicts
the strict inequality in Theorem~\ref{bound}.
\end{proof}

The sentence was fixed before the putative definition of a witness.
The collapse depends on that definition. The ordinal described by
$\D$ is recomputed in the extension, whereas the upper graph must
remain isomorphic to the one selected in the ground model.
This proves Theorem~\ref{main} together with Proposition~\ref{disj}.

In particular, the object $A'$ specified by \eqref{total} realizes
the situation described in the introduction. The theory $T$ proves
\[
 \exists\Xi\,\exists\Theta\
       \bigl(L(\Xi)\land\EW(B,R)\land\exists i:A'\mono B\bigr).
\]
A witness for this sentence in the sense of \eqref{ep} would yield
one for \eqref{counter}
by retaining only the graph, as in the proof of
Proposition~\ref{conditional}. Even if the embedding itself is
left unspecified, there is no such witness.

\Needspace{9\baselineskip}
\begin{cor}\label{notS}
The sentence $\exists\Theta\,F(B,R)$ of Proposition~\ref{noep}
is not provable in $S$.
\end{cor}
\begin{proof}
Otherwise Saving's existence theorem for $S$
\cite[Theorem~3.9.1]{Saving} would give both proofs
in \eqref{ep} already in $S$, and hence in $T$.
\end{proof}

\subsection{A single instance of replacement over a subterminal base}

For a structural assertion $P$ write $P^{\Set}$ for its reading in
the category of sets of a material universe. Denote by $\mathsf R_\D$
the assertion that over $U=\{*\in\one:\C\}$ there is a diagram
whose fibers all satisfy \eqref{diagram}. This is the conclusion
of the instance of \eqref{rc} used in Proposition~\ref{conditional},
and its premise follows from the definition of $U$.

For a material set $b$ consider the bounding condition
\begin{equation}\label{weakbound}
 J(b)=\bigl(\C^{\Set}\to\exists\Delta\,
          (\D^{\Set}(\Delta)\land\exists i:A\mono b)\bigr),
 \qquad \sigma=\exists b\,J(b).
\end{equation}
Here the diagram and the injection are interpreted in material sets.
The bound mentions only vertices. For our particular diagram it
also bounds the possible edge relations, and this allows us to
recover the entire family.

\Needspace{8\baselineskip}
\begin{lemma}\label{bounding}
In $\IR$ we have $\sigma\leftrightarrow(\mathsf R_\D)^{\Set}$.
\end{lemma}
\begin{proof}
The total vertex set of a family over $U$ supplies $b$. Under
$\C^{\Set}$ the point of $U$ gives a fiber whose vertex set
injects into $b$.

Conversely, fix $b$ satisfying $J$. Work throughout in the
category of material sets. First, the two arrows of any solution
of $\D$ are jointly monic in the ordinary sense. Indeed, given
points $s,t$ with the same endpoints, apply the translated joint
monicity clause at $\one$, using $K(\one)$. Eliminating the
successive disjunctions with $p$ gives $p\lor s=t$. In the first
case $K(E)$ makes $E$ terminal, so again $s=t$. Equality on
points suffices.

Use separation on $\Pow b\times\Pow(b\times b)$ to form the set
of codes $c=(A_c,R_c)$ with $R_c\subseteq A_c\times A_c$ for
which the diagram of the two projections satisfies $\D$.
For any $u\in U$, we have $\C^{\Set}$. By $J(b)$ a code then
exists, since we can transport the vertices along an injection
into $b$ and identify the edges with their endpoint pairs.
For this same $u$, any two codes are uniquely isomorphic.

Form the set of triples $(u,c,x)$ with $u\in U$, $c$ a code and
$x\in A_c$. Form the corresponding set with $x\in R_c$ as well.
In each set identify two triples over the same $u$ when the
unique isomorphism carries their last coordinates to one another.
Uniqueness gives the identity, inverse and composition laws, so
these are equivalence relations. For either set of triples $H$,
separate from $\Pow H$ the subsets of the form
$\{s\in H:s\sim t\}$ for some $t\in H$. Both projections descend to the
quotients over $U$. For fixed $u$ any one code maps isomorphically
to the fiber by sending each element to its class. Injectivity
uses the identity law, and surjectivity follows by transport from
the code of a representative. Thus that fiber satisfies $\D$.
The two quotients were formed before fixing $u$, without choosing
representatives over $U$.
\end{proof}

\paragraph{Sets represented by graphs.}
We recall the part of Shulman's interpretation needed here and in
Section~\ref{boolean}. Work first in $S$ and write $\E$ for the
ambient category. The material universe $\V$ consists of extensional
well-founded pointed graphs in which every vertex has a finite path
to the root. For a vertex $x$ of a graph $A$ let $A/x$ be the full
subgraph on the vertices with a finite path to $x$, rooted at $x$.
Paths of length zero are allowed. Equality in $\V$ is pointed
isomorphism. If $X$ has underlying graph $A$, write $|X|$ for the
object of immediate predecessors of its root. Its members are
represented by the graphs $A/x$ for $x\in|X|$, with distinct $x$
representing distinct members \cite[Lemmas~8.14--8.15 and
Definitions~8.16--8.17]{Shulman}.

The interpretation validates $\IR$ \cite[Theorem~8.18]{Shulman}.
We give some construction details to specify the edges at a new
root and account for possible repetitions of vertices. For an
extensional well-founded graph $A$ and a subobject $U\subseteq A$
put
\[
                     [U]_A=(\Pow A)/U,
\]
using the relation of Lemma~\ref{chain} on $\Pow A$. The enlargement
itself does not use $\WFM$. The map $p$ of that proof identifies
$A/x$ with $(\Pow A)/p(x)$ since it is monic and preserves and
reflects the full predecessor sets. Thus the members of $[U]_A$
are exactly the $A/x$ for $x\in U$, and $|[U]_A|\iso U$.

For separation on $X$ take those $x\in|X|$ for which $A/x$
satisfies the given predicate. Full separation in $S$ defines
this $U$ even for an unbounded predicate. For the power set take
\[
               [\,\{U\in\Pow A:U\subseteq |X|\}\,]_{\Pow A}.
\]
Its members are precisely the graphs $[U]_A$ just described.
Every material subset $Y$ of $X$ occurs, since we may take
$U=\{x\in|X|:A/x\in Y\}$ and apply material extensionality.

When joining several graphs, attach a fresh root with exactly the
prescribed predecessors, restrict to vertices with a path to it,
and take the extensional quotient by the largest bisimulation.
The quotient preserves full predecessor sets and is injective on
each old extensional initial segment
\cite[Lemmas~8.21 and~8.27]{Shulman}. In particular for replacement,
$\RC$ gives a diagram of pointed graphs over $|X|$ since isomorphisms
between possible values at each $x$ are unique. Join the fibers
by making their roots the predecessors of a new root. Induction
in each fiber and then at the new root proves well-foundedness.
The quotient represents the required range. Full separation also
gives well-founded induction for the predicates used in set induction
\cite[Lemmas~8.44 and~8.46]{Shulman}.

The functor
\begin{equation}\label{members}
              \Set(\V)\longrightarrow\E,\qquad Z\longmapsto |Z|
\end{equation}
is fully faithful \cite[Lemma~8.34]{Shulman}. For an ambient map
$f:|X|\to |Y|$ use structural separation with parameter $f$ on
$|X\times Y|$ to cut out its graph. The construction $[U]_A$
represents this graph as a material subset of the product. Its
values determine it.
With $\WFM$ every object is isomorphic to a subobject $U$ of
some extensional well-founded graph $A$. Then $[U]_A$ proves
essential surjectivity \cite[Lemma~9.1]{Shulman}.

\Needspace{9\baselineskip}
\begin{cor}\label{oneinstance}
The theory $\IR$ proves neither $\sigma$ nor $(\mathsf R_\D)^{\Set}$.
Moreover, the equivalent extensions
\[
                 \IR+\sigma,\qquad \IR+(\mathsf R_\D)^{\Set}
\]
fail the material set existence property, as witnessed by $\sigma$.
\end{cor}
\begin{proof}
Expand $J(b)$ into the pure language of membership and equality,
eliminating all defined terms. The material set existence property
would give, for a proof of $\sigma$, a formula $Q(b)$ and a proof of
\begin{equation}\label{materialunique}
                     \exists! b\,\bigl(J(b)\land Q(b)\bigr).
\end{equation}
We claim that $\IR+(\mathsf R_\D)^{\Set}$ cannot prove
\eqref{materialunique} for any formula $Q$.

Work now in $T$. By the graph interpretation above and $\WFM$,
the functor \eqref{members} is an equivalence. Thus the two categories agree on
structural assertions \cite[Lemmas~3.4--3.5]{Shulman}. In the
quantifier steps one lifts an object up to isomorphism and
transports the formula, or lifts an arrow between fixed objects
by full faithfulness. This never requires a simultaneous choice
of representatives. In particular $\V$ satisfies
$(\mathsf R_\D)^{\Set}$, since $T$ proves $\mathsf R_\D$.

A proof of \eqref{materialunique} would therefore specify in $T$
a context consisting of a graph $Z$, its jointly monic edge pair,
a terminal object and a map from it selecting the root. Require
accessibility, extensionality, well-foundedness and the interpretations
of $J$ and $Q$. Material existence gives a solution, and material
uniqueness gives an isomorphism between any two solutions. This
isomorphism is unique by well-founded induction
\cite[Lemma~8.15]{Shulman}. Its vertex map determines the edge
map, and the map on the terminal object is unique.

Under $\C$, the interpretation of $J$ now gives a solution of
$\D$ and an embedding of its carrier into $|Z|$, hence into the
vertex object of $Z$. Forgetting the root selects a graph
satisfying \eqref{counter}. This supplies exactly the context,
formula and assignment in \eqref{ep}, contrary to
Proposition~\ref{noep}. Lemma~\ref{bounding} now gives the failure
of the set existence property in both extensions. Finally $\IR$ itself has that
property for term-free formulas \cite[Corollary~8.15]{Moc}.
It cannot prove $\sigma$ and hence cannot prove the indicated
replacement instance.
\end{proof}

\section{The arithmetic of replacement}\label{boolean}

We now work in $S$. Let $\Sc$ denote $S$
with classical logic. The material universe of pointed graphs used
in Corollary~\ref{oneinstance} already interprets $\ZF$ in $\Sc$.
The axiom $\WFM$ was needed there to return from the material
universe to \emph{all} objects of the ambient category. For
arithmetic we need only return to the natural numbers.

We shall interpret $\Sc$ in $S$ using relative double negation,
with a parameter to be chosen at the end as in Friedman's
argument for $\Pi^0_2$ sentences \cite{Friedman}. The main issue
is the premise of replacement. In the interpretation a solution
may exist only locally, and the objects in a solution need not
belong to any previously given family. An isomorphism between
two given solutions, however, is a tuple of arrows between fixed
objects.

\subsection{Relative double negation and sheaves}\label{sheaves}

Take a fresh ambient truth value $t:\one\to\Omega$ and put
$a=(t=\mathsf{true})$. Rename all variables of the derivation
to be interpreted, including eigenvariables, apart from these
ambient parameters. By full separation we can later specialize
$t$ to the truth value of any ambient formula. Set
\[
                         jP=((P\to a)\to a).
\]
Call $C$ stable if $jC\to C$. We shall frequently use the rule
\begin{equation}\label{elim}
        jP,\quad P\to C,\quad jC\to C
                        \quad\Longrightarrow\quad C .
\end{equation}
Indeed $j$ is monotone. It is inflationary and idempotent, and
$j(P\land Q)\leftrightarrow jP\land jQ$. For the reverse implication,
given $P\land Q\to a$, a proof of $P$ yields $Q\to a$ and thus $a$
by $jQ$. Now apply $jP$. Also $j\bot\leftrightarrow a$.
Conjunctions of stable propositions are stable, as are implications
with stable consequent and universal quantifications of stable
propositions. The last assertion follows by specializing to each
variable, including an unbounded object variable.

Applying $j$ to a variable truth value gives a Lawvere--Tierney
topology on the ambient topos $\E$. For a subobject $D\mono X$
the closure has point predicate $j(x\in D)$. To justify this
pointwise reading, inclusion of two subobjects can be tested on
points by strong generation. At a point, the Heyting implication
of their truth values holds exactly when the first pulled-back
subobject of $\one$ is contained in the second. This is precisely
implication between the two membership assertions. Applying the
observation twice gives the displayed definition of $j$ on points.
Thus $D$ is dense if $j(x\in D)$ holds for every $x\in X$. A sheaf admits unique
extension of maps along dense monos. We write $\Sh_j(\E)$ for
the full category of sheaves. Quantifying over sheaves simply restricts
an object quantifier by the sheaf condition. We use the
elementary construction of the associated sheaf
\cite[Chapter~V, \S\S 2--3]{MM} and recall the details that
matter for the interpretation.

The object $\Omega_j$ of fixed points of $j$ classifies closed
subobjects. It is a sheaf. A closed subobject on a dense domain
extends by taking its closure in the codomain, and two closed
extensions agree since each is the closure of its restriction.
A subobject of a sheaf is a sheaf precisely when it is closed.
Indeed a map extending into the ambient sheaf lands in a closed
subobject if it does so on a dense domain. Conversely, if the
subobject is a sheaf, extend its identity to its closure and use
uniqueness in the ambient sheaf. Finite limits of sheaves are
computed in $\E$, by extending the components of a cone. Also
$Y^X$ is a sheaf whenever $Y$ is, since products with $X$
preserve dense monos.

The unit $\eta_X:X\to L_jX$ is obtained by taking the closure of
the image of the map
\[
                    X\longrightarrow\Omega_j^X,\qquad
                    x\longmapsto(z\mapsto j(z=x)).
\]
In particular
\begin{equation}\label{unit}
  \forall y\in L_jX\ j\exists x\in X\ (\eta_Xx=y),
  \qquad
  \eta_Xx=\eta_Xx'\ \longleftrightarrow\ j(x=x').
\end{equation}
The first assertion is density of the image, since projectivity of
$\one$ lifts any point of the image along the regular epimorphism
from $X$. For the second,
evaluate equal predicates at $x$. In the reverse direction use
preservation of conjunctions by $j$ and transitivity of equality.
Equality of points of a sheaf is stable, since its diagonal is
closed. Thus every map from $X$ to a sheaf identifies the kernel
pair of $\eta_X$ by \eqref{unit}, factors through the image, and
extends uniquely to the closure. This is the reflection property.

The reflector preserves finite limits. To see the comparison
directly, the map $X\times Y\to L_jX\times L_jY$ satisfies the
two tests in \eqref{unit} by preservation of conjunctions. For
an equalizer $E\mono X$ of $f,g:X\to Y$, the induced map
\[
              E\longrightarrow\operatorname{Eq}(L_jf,L_jg)
\]
also satisfies them. Equality is tested in $L_jX$. For density,
a point on the right is locally $\eta_Xx$ by \eqref{unit}, and
then $\eta_Y(fx)=\eta_Y(gx)$ gives $j(fx=gx)$. By \eqref{elim}
this suffices for local membership in the image of $E$. The same
image and extension argument therefore exhibits the indicated
maps as reflections. The terminal object is already a sheaf.
The reflector also inverts dense monos by the sheaf extension
property. These arguments use only finitely many representatives
of universal constructions at a time.

\subsection{The interpretation and unique arrows}

Interpret objects by sheaves and arrows by maps between them.
For open formulas we assume that the object parameters are sheaves,
with the ambient parameters held fixed. On
primitive formulas the translation is
\[
\begin{aligned}
 (f=g)^j&=(f=g), & \bot^j&=a, & \top^j&=\top,\\
 (B\land C)^j&=B^j\land C^j,&
 (B\lor C)^j&=j(B^j\lor C^j),&
 (B\to C)^j&=B^j\to C^j,\\
 (\forall x\,B)^j&=\forall x\,B^j,&
 (\exists x\,B)^j&=j\exists x\,B^j .
\end{aligned}
\]
The quantifiers on the right carry the indicated restrictions.
For example, an object quantifier on the last line gives
\[
 (\exists X\,B)^j
       =j\exists X\,(\mathsf{Sheaf}_j(X)\land B^j).
\]
An equation of arrows into a sheaf is stable. Apply stability of
equality at every point and use the ambient generator. Hence every
translated formula is stable by induction. Each is also implied by
$a$, since $a$ implies $jP$ for every $P$.

The rule \eqref{elim} proves the translated elimination rules for
disjunction and existence, even for unbounded quantifiers. The
other intuitionistic rules follow from the clauses and stability.
Since $j(P\lor(P\to a))$ holds for every $P$, excluded middle
is valid in the translation. Repeated use of \eqref{elim}
also allows us to write a translated existential tuple as a single
$j$ applied to the ordinary restricted existential tuple. We call
$j\exists x\,P(x)$ local existence.

\Needspace{9\baselineskip}
\begin{lemma}\label{unique}
Let $Y$ be a sheaf and let $P(y)$ be stable. If
\[
 j\exists y\in Y\,P(y),\qquad
 \forall y,z\in Y\ \bigl(P(y)\land P(z)\to y=z\bigr),
\]
then $\exists!y\in Y\,P(y)$ in the ambient theory.
\end{lemma}
\begin{proof}
Full separation gives the subobject cut out by $P$. It is closed
by stability, hence a sheaf. By uniqueness its map to $\one$ is
monic, and by local existence this mono is dense. Extending the
identity of the subobject along this mono gives the required point.
\end{proof}

In particular translated unique existence of a tuple of maps
between fixed sheaves, subject to stable conditions, is equivalent
to actual unique existence. If uniqueness is expressed inside
the existential quantifier, first deduce pairwise equality from
the local unique witness using \eqref{elim}, since equality is
stable. Then apply Lemma~\ref{unique} to the product of the
corresponding exponentials.

For example, given diagrams with objects $A_i$ and $B_i$, put
both directions of their proposed isomorphism in the sheaf
\begin{equation}\label{isotuples}
                \prod_i\bigl(B_i^{A_i}\times A_i^{B_i}\bigr).
\end{equation}
The inverse equations and the commutative squares are stable.
Adding the inverse variables preserves uniqueness because inverses
are unique. The lemma thus turns translated unique isomorphism
into actual unique isomorphism. To apply the same lemma to existence of the
diagrams themselves we would first need a sheaf parametrizing
the possible objects $A_i$. The next argument avoids this step.

\subsection{Replacement on a dense subobject}

\Needspace{9\baselineskip}
\begin{prop}\label{interpret}
For every theorem $B$ of $\Sc$, the theory $S$ proves $B^j$,
uniformly in the ambient parameter $a$.
\end{prop}
\begin{proof}
It remains to check the translations of the axioms of $S$.

\smallskip\noindent
\emph{The topos axioms.}
For a candidate limit cone of sheaves, the universal property
asserts unique existence of a mediating arrow satisfying equations
for each test cone. Lemma~\ref{unique} identifies the translated
property with the actual one in $\Sh_j(\E)$. The same argument
applies to exponential diagrams. Monicity between sheaves translates
as ordinary cancellation on sheaves. Such a mono is ambient monic,
since one can test on points using the terminal sheaf and then
use the ambient generator. Its domain is a closed subobject,
so $\Omega_j$ classifies it. The translated pullback condition
agrees with the actual one by the limit comparison, and the unique
classifying arrow is covered by Lemma~\ref{unique}. The actual
diagrams just constructed witness the translated existence axioms.

\smallskip\noindent
\emph{Natural numbers.}
Let $N$ be the ambient NNO. Use $L_jN$ with the reflected zero
and successor. For sheaves $A,Y$ the adjunction and preservation
of products give
\[
          \Hom(A\times L_jN,Y)\ \iso\ \Hom(A\times N,Y)
\]
by precomposition with $\id_A\times\eta_N$. A recursion problem
with parameter $A$ and values in $Y$ has a unique solution on
the right. Its extension on the left satisfies the equations
because they can be tested after this same precomposition.
Thus $L_jN$ satisfies the actual, and by Lemma~\ref{unique}
the translated, recursion property.

\smallskip\noindent
\emph{Well-pointedness.}
Suppose a mono of sheaves satisfies the translated assertion that
every point of its codomain lifts. Each lift exists locally and is
unique, so Lemma~\ref{unique} gives an actual lift. The ambient
strong generator makes the mono invertible. The initial sheaf
$L_j\zero$ is the closure of $\zero\mono\one$, classified by
$j\bot$, or equivalently by $a$. Its initial universal property
translates by Lemma~\ref{unique}. An actual point implies $a$, so
$j\exists h:\one\to L_j\zero$ implies $ja$, hence $a$. This is
translated nontriviality.

The remaining two axioms follow in the interpreted classical logic.
Indeed an object with no point is initial by strong generation
applied to the inclusion of $\zero$. Thus an epimorphism onto
$\one$ has a point, since $\zero\to\one$ cannot be epic in a
nontrivial topos. If two subobjects cover $\one$, they cannot
both be initial, so one has a point and is all of $\one$.

\smallskip\noindent
\emph{Separation.}
For a sheaf $X$ and sheaf parameters, form
$\{x\in X:F^j(x)\}$ by full separation in $S$. This subobject is
closed by stability and hence a sheaf. Its translated membership
agrees with actual membership by Lemma~\ref{unique} applied to
the lift through the inclusion.

\smallskip\noindent
\emph{Replacement of contexts.}
Let $X$ be the base sheaf. By the translated premise of \eqref{rc}
we have, for every $x\in X$,
\begin{equation}\label{local}
                       j\exists\Delta\,F^j(x,\Delta),
\end{equation}
where $\Delta$ ranges over diagrams of sheaves. For two actual
solutions we also have translated unique existence of an
isomorphism fixing the parameters. Even if uniqueness is phrased
relative to a locally given solution, the assertion for a fixed
pair is stable. By \eqref{elim} we may then assume that solution
given and compose the unique comparisons through it, using inverses.
By \eqref{isotuples} we obtain an actual unique isomorphism.

We cannot apply ambient replacement directly to \eqref{local}.
Instead, separate in the ambient theory
\begin{equation}\label{dense}
         i:D=\{x\in X:\exists\Delta\,F^j(x,\Delta)\}\mono X .
\end{equation}
The quantifier in \eqref{dense} still ranges over diagrams of
sheaves, but the existential assertion is ordinary. The formula
is unbounded, which is where full separation is needed.
Equation~\eqref{local} says precisely that $i$ is dense.

For $d\in D$ the ambient predicate on diagrams is
\[
                   \mathsf{Sheaf}_j(\Delta)\land F^j(i(d),\Delta),
\]
where the first conjunct runs through the new object variables.
It has a solution unique up to unique isomorphism. Keeping $X$
and the original parameters fixed, use ambient $\RC$ to obtain
one diagram $\Delta'$ over $D$. Each fiber $\Delta'_d$ is a
diagram of sheaves. The total objects need not be sheaves.

Reflect the total objects and arrows. The isomorphism
$L_jD\xrightarrow{L_ji}L_jX\iso X$ identifies the new base with
$X$. We thus obtain a diagram $\widehat\Delta$ over $X$.
Left exactness carries the constant family $D\times Y$ for any
sheaf parameter $Y$ to $X\times Y$, and the section
$(\id_D,i):D\to D\times X$ to the diagonal of $X$. For each $d\in D$ it
also gives the fiber comparison
\begin{equation}\label{fiber}
            (i(d))^*\widehat\Delta
                 \ \iso\ L_j(\Delta'_d)\ \iso\ \Delta'_d .
\end{equation}
Here $L_j$ preserves the fiber square and fixes its sheaf fiber
objects, which gives the first and second isomorphisms respectively.

Fix $x\in X$ and take an actual pullback diagram
$\widehat\Delta_x$. The assertion $F^j(x,\widehat\Delta_x)$ is
stable. An equality $i(d)=x$ proves it by \eqref{fiber} and
isomorphism invariance. Since $j\exists d\in D\,(i(d)=x)$ holds,
\eqref{elim} proves it for this $x$. The pullbacks just used
satisfy their translated universal properties. If the fiber
notation is expanded using existentially quantified pullbacks,
these actual pullbacks supply the witnesses. Thus
$\widehat\Delta$ witnesses the translated conclusion of
\eqref{rc}, completing the verification.
\end{proof}

\subsection{Returning to the natural numbers}

\begin{proof}[Proof of Theorem~\ref{arith}]
In $\Sc$, Shulman's interpretation by accessible pointed graphs
satisfies $\ZF$ \cite[Theorem~8.18]{Shulman}. In particular
structural replacement gives material replacement, separation
gives the induction used for set induction, and the logic is
classical. The graph for $\omega$ has carrier $N+\one$, with the
usual strict order on $N$ and an edge from each $n\in N$ to the
additional root \cite[Lemma~8.37]{Shulman}. By the description
of \eqref{members}, each member is represented by a unique $n\in N$.
Its predecessors represent the smaller finite ordinals. Thus zero and successor
on the members of this graph agree with zero and successor on $N$.
Primitive recursive operations then agree by their recursion
equations.

Let $\ZF$ prove
\begin{equation}\label{pi2}
                    \forall n\,\exists m\ r(n,m)=0
\end{equation}
for a primitive recursive function $r$. This form suffices by
coding finite tuples and using characteristic functions of
bounded arithmetic predicates. In $\Sc$ express \eqref{pi2}
universally over NNO diagrams and the finite list of diagrams
defining the primitive recursive operations used in $r$.
Proposition~\ref{interpret} and the actual sheaf diagrams give
in $S$
\begin{equation}\label{localarith}
       \forall x\in L_jN\quad j\exists y\in L_jN\
                            (r_j(x,y)=\eta_N(0)).
\end{equation}
Here $r_j$ is the operation defined by the same recursions in
sheaves. Reflection preserves the finite products, compositions
and recursion equations defining $r$. At each recursion step
uniqueness identifies the reflected arrow with the operation on
$L_jN$. Naturality of the unit therefore gives
\[
              r_j(\eta_N n,\eta_N m)=\eta_N(r(n,m)).
\]

Fix an ambient $n\in N$ and write $A_n=\exists m\in N\,(r(n,m)=0)$.
We first deduce $jA_n$. Specialize \eqref{localarith} at $\eta_N n$.
Since the goal is stable, \eqref{elim} allows us to assume a witness
$y$. The first part of \eqref{unit} allows us, for the same reason,
to take $y=\eta_Nm$ for an ambient $m$. The equation becomes
$\eta_N(r(n,m))=\eta_N(0)$, which by the second part of \eqref{unit}
gives $j(r(n,m)=0)$. Monotonicity gives $jA_n$.

Here $n$ is a free variable of the ambient theory. Generalize
over $t$ and then specialize it to the truth value of $A_n$
given by separation. Now $a\leftrightarrow A_n$, so $jA_n$ gives
\[
                          (A_n\to A_n)\to A_n .
\]
Applying this implication to the identity proves $A_n$.
Generalizing $n$ gives \eqref{pi2} in $S$.

For the other inclusions, $\IZF$ interprets both $T$ and $\SI$
in its category of sets. Material collection gives structural
collection, which gives $\RC$ by descent
\cite[Theorem~7.9 and Proposition~7.6]{Shulman}.
A transitive closure containing the elements of a given set
supplies a materialization using membership. The elementary topos
structure, constructive well-pointedness, NNO and separation are
the usual ones \cite[Theorem~3.7, Proposition~4.3 and
Lemma~6.1]{Shulman}. Both structural theories
extend $S$, and $\ZF$ proves the axioms of $\IZF$, including
collection. These interpretations preserve arithmetic and give
the claimed equalities.
\end{proof}

The arithmetic comparison gives another proof that $\IR$ cannot
establish all instances of $\RC$ in its category of sets. If it
could, it would interpret $S$ there and hence prove every
$\Pi^0_2$ theorem of $\IZF$. In particular it would prove the totality
statement $\forall n\,\exists s\,\mathsf{T}(e,n,s)$ for each
program index $e$ whose totality is provable in $\IZF$, where
$\mathsf{T}$ is Kleene's primitive recursive computation predicate.
This contradicts \cite[\S 3]{FS}.

Corollary~\ref{oneinstance} locates a failure of structural replacement
in $\IR$ over a base with at most one point. Passing from structural
replacement to structural collection also gives a strictly stronger
theory \cite[Corollary~6.2.2]{Saving}, but no sentence of the form
\eqref{pi2} distinguishes the two.

\end{document}